\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,left=1.07in,right=1.07in,top=1.00in,bottom=0.96in,
            headheight=14pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype}
\definecolor{ink}{HTML}{102842}
\definecolor{blue}{HTML}{194F80}
\definecolor{slate}{HTML}{425D76}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Few distinct chains in regular coverings of minimal LYM orders},
  pdfauthor={Nicholas Beauchamp},
  pdfsubject={Support minimization in three-rank LYM orders.}]{hyperref}
\makeatletter
\def\ps@review{%
  \def\@oddhead{\color{slate}\sffamily\footnotesize
    NICHOLAS BEAUCHAMP\hfil REGULAR COVERINGS}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\color{slate}\sffamily\footnotesize
    Preprint v2\quad\textbullet\quad 18 December 2026\hfill\thepage}%
  \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\heads}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\partprob}{\textsc{3-Partition}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\vertex}[3]{%
  \put(#1,#2){\circle{15}}\put(#1,#2){\makebox(0,0){\small$#3$}}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Few distinct chains in regular coverings\\[4pt]
of minimal LYM orders\par}
\vspace{9pt}
{\large\href{https://orcid.org/0009-0003-4940-3863}{Nicholas Beauchamp}}
\end{center}

\begin{abstract}
A regular covering of a ranked poset is a nonempty multiset of full chains
in which points of the same rank occur equally often. In 1983, West, Harper
and Daykin asked how efficiently one can compute the fewest distinct chains
in such a covering. We prove that deciding whether \(k\) distinct chains
suffice is \(\NP\)-complete even for minimal Lubell--Yamamoto--Meshalkin
(LYM) orders with rank sizes \(m,m+1,m\). Two trees force the edge
frequencies at a given total and leave a single transportation table to
optimize. For every minimal three-rank LYM order we show that increasing
the total above its minimum cannot reduce the number of distinct chains.
Our formula for this number gives a polynomial-time test for equality in
the upper bound of West, Harper and Daykin.
\end{abstract}

\heads{Two ways to count a covering}
Consider two bottom points, one middle point and two top points. All four
paths through the three levels are allowed. We can use each path once, or
pair the bottom points with distinct top points and use each resulting
path twice. Either way we use every edge twice. The first covering has four
distinct paths and the second has only two.

Let \(P\) be a finite ranked poset of height \(h\), with \(h+1\) nonempty
ranks \(P_0,\ldots,P_h\). Thus height two means three ranks.
Write \(n_i=|P_i|\) and \(\rho(x)=i\) for
\(x\in P_i\). A \emph{full chain} visits every rank. Assign each full
chain \(C\) a nonnegative integer multiplicity \(u_C\). We distinguish
the total size \(L\) and the support size \(s\) of the resulting multiset,
\[
 L=\sum_C u_C,\qquad s=|\{C:u_C>0\}|.
\]
A \emph{regular covering} has \(L>0\) and
\(\sum_{C\ni x}u_C=L/n_i\) for every \(x\in P_i\).

The \emph{LYM property} requires \(\sum_{x\in A}1/n_{\rho(x)}\le 1\)
for every antichain \(A\). Kleitman~\cite[Theorem~1, p.~79]{K} showed
that this is equivalent to the existence of a regular covering.
An LYM order is \emph{minimal} if deleting any one cover relation destroys
the property. We retain the vertices and their ranks and take the
transitive closure of the remaining edges.

For LYM orders, West, Harper and Daykin~\cite[Theorems~2 and~3]{WHD}
proved that the least
total is \(L_0=\lcm(n_0,\ldots,n_h)\) and that some covering of this total
has \(s\le |P|-h\). On p.~308 they ask whether one can compute the least
support efficiently, even for minimal orders.

\begin{theorem}\label{thm:main}
Given an explicit ranked diagram of height two and an integer \(k\ge 0\),
deciding whether the diagram is a minimal LYM order admitting a regular
covering with \(s\le k\) is \(\NP\)-complete. The same holds with the additional
requirement \(L=L_0\). Hardness holds already for rank sizes \(m,m+1,m\)
with both adjacent incidence graphs subdivided trees.
\end{theorem}

For every minimal three-rank LYM order, Theorem~\ref{thm:exact} gives the
same minimum support at every possible total. It also gives a polynomial
test for whether this minimum equals \(|P|-2\).
\newpage

\heads{Two trees on the same vertices}

We want the counts of chains through one middle point \(o\) to form a table
with prescribed row and column sums. To force these sums by regularity,
we make them the branch sizes of two trees rooted at \(o\).
Take positive integers \(w_1,\ldots,w_a\) and \(v_1,\ldots,v_b\) with
\begin{equation}\label{eq:room}
 \sum_{i=1}^a w_i=\sum_{j=1}^b v_j=m>0,\qquad a+b\le m.
\end{equation}
Both trees have vertex set \(Y=\{o\}\cup I\), the middle rank, with
\(o\notin I\) and \(|I|=m\). To form \(T_-\), partition \(I\) into
branches of sizes \(w_i\). In each branch designate one point as center.
Join it to \(o\) and to every other point in its branch. Form \(T_+\) similarly with sizes
\(v_j\). Reserve \(a+b\) distinct centers in \(I\) before filling the
remaining places independently in each tree.
\begin{center}
\setlength{\unitlength}{1pt}
\color{ink}
\begin{picture}(332,99)
  \put(65.76,82.84){\line(-3,-2){23.52}}\put(78.24,82.84){\line(3,-2){23.52}}
  \put(31.84,56.76){\line(-2,-3){9.68}}\put(40.16,56.76){\line(2,-3){9.68}}
  \put(108,55.5){\line(0,-1){12}}
  \vertex{72}{87}{o}\vertex{36}{63}{1}\vertex{108}{63}{2}
  \vertex{18}{36}{3}\vertex{54}{36}{4}\vertex{108}{36}{5}
  \put(72,10){\makebox(0,0){\small \(T_-\quad w=(3,2)\)}}
  \put(253.76,82.84){\line(-3,-2){23.52}}\put(266.24,82.84){\line(3,-2){23.52}}
  \put(224,55.5){\line(0,-1){12}}
  \put(291.84,56.76){\line(-2,-3){9.68}}\put(300.16,56.76){\line(2,-3){9.68}}
  \vertex{260}{87}{o}\vertex{224}{63}{3}\vertex{296}{63}{4}
  \vertex{224}{36}{2}\vertex{278}{36}{1}\vertex{314}{36}{5}
  \put(260,10){\makebox(0,0){\small \(T_+\quad v=(2,3)\)}}
\end{picture}\par
\end{center}
\noindent{\small\textbf{Figure 1.} Equal labels denote the same middle point.
A point with several neighbors on the left has just one on the right, except at \(o\).
Each tree edge will give one point in an outer rank.\par}

\medskip
For each edge of \(T_-\), introduce a bottom point covered by its two
endpoints. For each edge of \(T_+\), introduce a top point covering its
two endpoints. Take the transitive closure. Every point lies on a full
chain, and each specified relation goes up exactly one level, so these are
precisely the covers. The diagram has \(3m+1\) points and \(4m\) covers.
Each adjacent incidence graph subdivides every edge of its tree once.

\subhead{Forced frequencies}
The coprime rank sizes \(m\) and \(m+1\) both divide \(L\), so
\(L=m(m+1)t\) for an integer \(t\ge 1\). Each outer point occurs
\((m+1)t\) times and each middle point \(mt\) times. The next lemma
applies the rule of Etkind and Lev~\cite[Theorems 5.2 and 6.1]{EL}
at scale \(t\).
\begin{lemma}\label{lem:tree}
For an edge \(e\) of either tree and an endpoint \(y\), let \(C(e,y)\)
be the component of the tree minus \(e\) that excludes \(y\).
The unique incidence counts with these point totals assign
\(t|C(e,y)|\) copies to the incidence between the point for \(e\) and \(y\).
\end{lemma}

\begin{proof}
The two component sizes for an edge sum to \(m+1\). At \(y\) the opposite
components for the incident edges partition \(Y\setminus\{y\}\). Thus the
proposed counts have both required sums and are positive. The difference
of two solutions sums to zero at every vertex of the subdivided tree. At
a leaf the sole incident difference must vanish. Remove this leaf and
repeat until all differences vanish.
\end{proof}

\subhead{Example}
In Figure~1, removing \(o1\) from \(T_-\) separates three points from
\(o\). At \(t=1\), the corresponding bottom point sends three copies
to \(o\) and three to point \(1\). The bottom point for \(o2\) sends two
copies to \(o\) and four to point \(2\). Thus \(o\) receives \(3+2=5\) copies.
\newpage

\heads{Pairing the incoming and outgoing copies}

\begin{proposition}\label{prop:tables}
For every choice of trees as above, the diagram is a minimal LYM order.
At total \(m(m+1)t\), its regular coverings correspond bijectively to
nonnegative integer tables \(X=(X_{ij})\) with row sums \(tw_i\) and
column sums \(tv_j\). The support size of the covering is
\begin{equation}\label{eq:support}
  s=3m-a-b+|\supp X|,\qquad
  \supp X=\{(i,j): X_{ij}>0\}.
\end{equation}
\end{proposition}

\begin{proof}
At each middle point \(y\), form a table with one row per bottom neighbor
and one column per top neighbor. The entry at a row and column counts
copies of the chain joining those two points through \(y\).
Lemma~\ref{lem:tree} fixes each row and column sum. Conversely, any
tables with these sums give a regular covering. The tables can be chosen
independently because each full chain visits just one middle point.

At \(o\) the components opposite the root are precisely the branches.
The row sums are therefore \(tw_i\) and the column sums \(tv_j\). Such
a table exists at scale one. Take \(X_{ij}\) to be the number of points
of \(I\) in both branch \(i\) of \(T_-\) and branch \(j\) of \(T_+\).
Multiplying these entries by \(t\) gives a table at every scale.

For \(y\ne o\), let \(d_-(y)\) and \(d_+(y)\) be its degrees in the two
trees. Since the sets of centers are disjoint, at least one degree is
one. In a single row each entry is its column sum, and in a single
column each entry is its row sum. The table is therefore unique and all
its entries are positive. It contributes \(d_-(y)+d_+(y)-1\) distinct
chains. Each tree has degree sum \(2m\). After excluding the root we get
\[
  \sum_{y\ne o}\bigl(d_-(y)+d_+(y)-1\bigr)
   =(2m-a)+(2m-b)-m=3m-a-b.
\]
This proves the bijection and~\eqref{eq:support}. The covering at scale
one establishes the LYM property and attains the least possible total.

To check minimality, choose a tree edge \(e\) with endpoint \(y\) and
delete the incidence between the outer point for \(e\) and \(y\).
Write \(r=|C(e,y)|\). The \(r-1\) outer points for edges
internal to \(C(e,y)\), together with the point for \(e\), now have all
their middle neighbors in \(C(e,y)\). They form an antichain with the
\(m+1-r\) middle points outside it. The weight of this antichain is
\[
  \frac{r}{m}+\frac{m+1-r}{m+1}=1+\frac{r}{m(m+1)}>1.
\]
The same argument applies to either outer rank.
\end{proof}
\subhead{Reading Figure~1}
In the illustrated trees the left branches are \(\{1,3,4\}\) and \(\{2,5\}\).
The right branches are \(\{2,3\}\) and \(\{1,4,5\}\). Their intersections give
\(X=\left(\begin{smallmatrix}1&2\\1&1\end{smallmatrix}\right)\).
Changing to \(\left(\begin{smallmatrix}0&3\\2&0\end{smallmatrix}\right)\)
preserves both margins and reduces the support from \(15\) to \(13\).

\subhead{The local optimization problem}
Minimizing \(|\supp X|\) is fixed charge transportation with unit fixed
charges and no variable costs. See Schrenk, Finke and Cung~\cite{SFC},
Chen, Li and Liang~\cite[\S5 and Theorem~7]{CLL} and the journal
article~\cite{LLCX}. In debt clearing, P\u{a}tca\c{s}~\cite[Lemma~8 and
Theorem~9]{Patcas} uses one payment per item as a \partprob{} threshold.
In flow decomposition, Vatinlen et al.~\cite[Appendix A, Fig.~8]{VCCM}
use the same \(3q\) incoming and \(q\) outgoing flows at one vertex as
in Section~4. Here uniform frequencies within ranks force these flows,
up to a common factor, in a minimal LYM order.
\newpage

\heads{Proof of Theorem~\ref{thm:main}}

\subhead{Hardness}
We reduce from \partprob{} with numbers encoded in unary. This problem
is NP-complete by the strong NP-completeness result
of~\cite[Theorem~4.4]{GJ}. Given positive integers \(q,d\) and \(3q\)
positive item sizes \(w_i\) satisfying
\[
 \sum_i w_i=qd,\qquad d/4<w_i<d/2,
\]
can we divide the items into \(q\) triples of sum \(d\)? If necessary
we multiply all sizes and \(d\) by four to ensure \(d\ge4\).

Use the construction of Section~2 with one row for each item and one
column for each of \(q\) bins of capacity \(d\). Thus
\[
 a=3q,\qquad b=q,\qquad v_j=d,\qquad m=qd.
\]
We have room for the two sets of centers since \(4q\le m\).
By~\eqref{eq:support}, every covering uses exactly \(3m-4q\) distinct
chains away from the root. Each of the \(3q\) rows at the root has
positive sum and needs at least one occupied cell. Choose the budget
to be the sum of these two lower bounds,
\[
       k=(3m-4q)+3q=3m-q.
\]
A covering meets this budget precisely when each row uses a single
cell. In that case the entire item goes into one bin. If row \(i\) uses
column \(f(i)\), the column sums give
\[
    \sum_{i:\, f(i)=j} t w_i=t d
    \quad\Longrightarrow\quad
    \sum_{i:\, f(i)=j} w_i=d.
\]
Two items weigh less than \(d\), and four weigh more than \(d\), so
each bin holds exactly three. Cancelling \(t\) shows why even a covering
with arbitrarily many repetitions yields a partition of the original items.

Conversely, given a partition, put \(w_i\) in the column assigned to row
\(i\) and zeros elsewhere in that row. Proposition~\ref{prop:tables} gives
a covering at scale one with \(s=k\). Thus a solution to \partprob{}
suffices even when the total must be \(L_0\).

The diagram has \(3m+1\) vertices and \(4m\) cover relations. Reserve
the first \(3q\) and next \(q\) points of \(I\) as centers, then fill
each tree in order. Since \(m\) is the sum of the item sizes, this
takes polynomial time in the unary input length.

\subhead{Recognizing minimal LYM orders}
First check that the diagram has three nonempty ranks and all edges
go up exactly one rank. Every point must lie on a full chain, since it
has positive frequency in any regular covering. A point with no neighbor
in an adjacent rank forms an antichain of weight greater than one
with that entire rank.

For each adjacent pair of ranks, test whether its edges can carry
nonnegative integer flows totaling \(L_0/n_i\) at each point of rank \(i\).
These are bipartite flow problems. A regular covering of total \(L_0\)
gives both flows. Conversely, we can pair the incoming and outgoing
copies at each middle point in any order to get such a covering. By
the LYM equivalence and~\cite[Theorem~2]{WHD}, this test is exact.

Repeat the LYM test after deleting each edge in turn, retaining all
points and their ranks. A deletion leaving a point on no full chain fails
the test immediately. The original order is minimal if it passes and
every deletion fails. There are polynomially many flow tests and each
has total flow at most \(L_0\le n_0 n_1 n_2\).
\newpage

\subhead{Certificates at the least total}
List at most \(k\) distinct legal triples with positive integer multiplicities.
Check that the multiplicities sum to \(L_0\) and that each point of rank
\(i\) occurs exactly \(L_0/n_i\) times. Both the number of possible
triples and \(L_0\) are at most \(n_0n_1n_2\).

\subhead{Certificates with unrestricted repetitions}
An unrestricted covering might have large multiplicities. We show that
a polynomial number of bits always suffices to certify its support bound.
Let \(N=|P|\). Given a covering supported on a set \(S\) of at most
\(k\) legal triples, divide each multiplicity by the total to obtain weights
\(p_C\) satisfying
\begin{equation}\label{eq:cert}
  p_C\ge0,\qquad
  n_{\rho(x)}\sum_{C\in S:\,x\in C} p_C=1 \quad (x\in P).
\end{equation}
Summing the equations over one rank gives \(\sum_C p_C=1\).
Clearing denominators in any rational solution produces a covering
with support contained in \(S\).

If~\eqref{eq:cert} is feasible, choose a solution with the fewest positive
entries. The corresponding columns of the equation matrix are linearly
independent. Otherwise, choose a nonzero dependence with a negative
coefficient. Adding a positive multiple of the dependence to those entries
preserves the equations. Stop when the first positive entry reaches zero.
This gives a solution with fewer positive entries, a contradiction.

For \(r\le N\) positive entries, select \(r\) independent rows of this
column submatrix. Cramer's rule gives rational weights. Each relevant
determinant has absolute value at most \(r!\,N^r\), including those with
a column replaced by ones. Thus each numerator and denominator uses
\(O(N\log N)\) bits. The triples and weights are verifiable in polynomial
time. This proves membership in \(\NP\) for both versions and completes
the proof of Theorem~\ref{thm:main}.\hfill\(\square\)
\heads{One extra distinct chain}

Take \(q=2\) and \(d=13\). Both instances below have ranks \(26,27,26\),
least total \(702\) and support budget \(76\). Away from the root there
are \(3\cdot26-6-2=70\) forced distinct chains. Here are optimal root
tables at scale one, with zeros shown as dots. Each row shows how one item is divided
between the bins. Each column sums to \(13\).
\[
\begin{array}{c@{\quad}c@{\quad}c}
 \text{row sums}&\text{two bins}&\text{support}\\[3pt]
 \begin{pmatrix}4\\4\\4\\4\\5\\5\end{pmatrix}&
 \begin{pmatrix}4&\cdot\\4&\cdot\\\cdot&4\\\cdot&4\\5&\cdot\\\cdot&5\end{pmatrix}&
 70+6=76
\end{array}
\qquad\qquad
\begin{array}{c@{\quad}c@{\quad}c}
 \text{row sums}&\text{two bins}&\text{support}\\[3pt]
 \begin{pmatrix}4\\4\\4\\4\\4\\6\end{pmatrix}&
 \begin{pmatrix}4&\cdot\\4&\cdot\\4&\cdot\\\cdot&4\\\cdot&4\\1&5\end{pmatrix}&
 70+7=77
\end{array}
\]
On the left, each bin takes \(4+4+5\). On the right, all items are even,
so no group of whole items totals \(13\). A table with six occupied
cells would yield just such a group after cancelling \(t\). Splitting
the item of size six into one and five attains seven cells at scale one.
Multiplying this table by \(t\) attains the same support at every scale.

Each order has 79 points and height two. The upper bound of West, Harper
and Daykin is \(79-2=77\). Only the second order requires all 77 chains,
although both orders have the same rank sizes and least total.
\newpage

\heads{When is the upper bound attained?}

West, Harper and Daykin~\cite[p.~308]{WHD} also asked when every regular
covering needs at least \(|P|-h\) distinct chains. We answer this question
for minimal LYM orders of height two.

Let \(P\) be such an order, with \(N=|P|\) and \(L_0=\lcm(n_0,n_1,n_2)\).
The \emph{admissible totals} are precisely the positive multiples of \(L_0\).
Uniform frequencies require divisibility by each rank size, and we can
repeat a covering of total \(L_0\). Denote the bipartite graphs between
successive ranks by \(G_-,G_+\) and their component counts by \(c_-,c_+\).

\subhead{Why the edge counts are forced}
Label each edge by the number of chains using it, counting repetitions.
Every label must be positive, since an edge of label zero could be
deleted without affecting the covering. Both graphs are forests
by~\cite[Remark~1]{WHD}. Indeed, on a cycle choose an edge of smallest
label \(z\). Subtract \(z\) from this edge and alternately add and
subtract \(z\) on the remaining edges around the cycle. The cycle has
even length, so all point totals are unchanged. Pairing the copies at
each middle point gives a covering with the chosen edge unused.

Consider an edge of either forest between ranks of sizes \(u,v\), drawn
left to right. Cut the edge and let \(i,j\) count the left and right
vertices in the component containing its left endpoint. Subtract the
right point totals from the left point totals in this component. Every
internal edge cancels, leaving just the label of the cut edge. At total
\(L\) it is therefore \(L(i/u-j/v)\). Thus fixing \(L\) determines all
labels, and increasing \(L\) scales them together.

\subhead{Balanced blocks}
At a middle point \(y\), list the incoming and outgoing labels at total
\(L_0\). Write \(d_y,e_y\) for the lengths of the lists. Both lists sum to
\(W=L_0/n_1\). A \emph{balanced block} consists of a nonempty set of
incoming indices and a nonempty set of outgoing indices with equal sums.
Equal labels on different edges have separate indices. Let \(\kappa_y\)
be the largest number of balanced blocks partitioning all indices at \(y\).

\begin{theorem}\label{thm:exact}
For a minimal LYM order on three ranks the minimum support at
\emph{every} admissible total equals
\[
 s(P)=N-c_--c_+-\sum_{y\in P_1}(\kappa_y-1).
\]
Equality \(s(P)=N-2\) holds precisely when both graphs are connected
and, at every middle point, the only common subset sums of the two lists
are \(0\) and \(W\). This condition is decidable in polynomial time.
\end{theorem}

\begin{proof}
At \(y\) form the table of chain multiplicities as in Section~3. Join a
row to a column for each positive entry. Every connected component of this
bipartite graph is a balanced block, since the same entries contribute
to the row and column sums within that component. A connected component
on \(r\) vertices has at least \(r-1\) edges. With \(d_y+e_y\) vertices and
at most \(\kappa_y\) components, the graph has at least
\(d_y+e_y-\kappa_y\) edges.

Conversely, choose a partition into \(\kappa_y\) blocks. Within each block,
pick a row and a column with positive remaining sums. Enter the smaller
sum in their cell and deduct it from both sums. At least one index is
exhausted at each step, and two at the last. A block on \(r\) indices
therefore needs at most \(r-1\) positive entries. All entries are integers.
This proves the local minimum \(d_y+e_y-\kappa_y\), the balanced partition
identity of~\cite[\S5]{CLL}. Common scaling preserves the partitions.

\newpage
The tables can be chosen independently once the labels are fixed. Each
chain visits one middle point, so the minimum supports add. The forests
have \(n_0+n_1-c_-\) and \(n_1+n_2-c_+\) edges. Counting these edges
at their middle endpoints gives
\[
 \sum_y(d_y+e_y-\kappa_y)
  =N+n_1-c_--c_+-\sum_y\kappa_y,
\]
as claimed.

Both component counts and every \(\kappa_y\) are at least one. The minimum
equals \(N-2\) precisely when all of them equal one. If a partition has
two or more blocks, any one block gives a common subset sum strictly
between \(0\) and \(W\). Conversely, subsets with such a common sum
form one block and their complements form a second.

Compute components and labels by tree traversal. For each list, mark
zero initially. For each label \(z\), scan from \(W\) down to \(z\),
marking \(j\) if \(j-z\) is marked. Since we scan downwards, any mark
at \(j-z\) predates the current scan. Each edge can therefore be used
at most once. By induction, the final marks are exactly the
subset sums. Compare the two lists of marks at positions \(1,\ldots,W-1\).
Since \(W\le n_0n_2\) and the two forests together have \(O(N)\) edges,
the scans take \(O(N^3)\) elementary operations.
\end{proof}

\subhead{Three bins}
For the trees of Section~2 both graphs are connected, and only the root
can have more than one block. Thus \(s(P)=3m-\kappa_o\).
In Section~4, meeting the budget requires \(\kappa_o=q\), one block
per bin. Attaining the upper bound requires \(\kappa_o=1\). With two
bins these exhaust the possibilities.

For three bins of capacity 13, consider the nine items
\(4,4,4,4,4,4,4,5,6\). One bin takes \(4+4+5\), giving one balanced block
and leaving a second block of total 26. Every group of sum 13 needs
the only odd item, so three separate blocks are impossible. Hence
\(\kappa_o=2\) and \(s(P)=3\cdot39-2=115\), between the budget 114 and
the upper bound 116.
\heads{Scope and verification}

\subhead{Approximation}
Theorem~\ref{thm:main} concerns exact optimization. Write \(C=3m-a-b\)
for the fixed cost away from the root in~\eqref{eq:support} and \(r^*\)
for the minimum support at the root. An \(\alpha\)-approximation for
total support permits a root support \(r\) satisfying
\[
 C+r\le\alpha(C+r^*)\qquad\Longleftrightarrow\qquad
 r\le\alpha r^*+(\alpha-1)C.
\]
The extra term prevents us from inferring the same approximation
ratio for transportation by this reduction alone.

\subhead{Finite check}
For rank sizes from one to four, we enumerated 28,251 minimal labelled
three-rank LYM diagrams. Relabelling within ranks reduced these to 101
representatives. For each representative, two mixed integer programs
minimized support on full triples, one using integral multiplicities of
total \(L_0\), the other using normalized masses. Both agreed with
Theorem~\ref{thm:exact} throughout. The upper bound was attained in 4,334
labelled diagrams. We checked feasible witnesses by rational arithmetic.
The solver's lower bounds are numerical and play no role in the proof.
\newpage

\subhead{Formal verification}
The \href{https://github.com/OneMoreCupOfCoffee/regular-coverings/releases/tag/v2}{Lean~4 supplement}
states four claims in \texttt{formal/Question.lean}. The theorem
\texttt{Review.certified} in \texttt{formal/Seal.lean} assembles the proofs.
The first claim, \texttt{construction}, realizes the two lists
under~\eqref{eq:room}. The second, \texttt{reduction}, proves feasibility
at scale one and positivity of the required incidences. It equates the
budget test at \(3m-b\) with assigning whole rows to columns of the
prescribed totals, under both conventions on repetitions.

The third claim, \texttt{partition}, specializes the reduction to the
bounded item data. It gives the equivalence at \(3qd-q\) for every
realization. The fourth, \texttt{faithful}, identifies paths with legal
triples and proves that the unrestricted path model agrees with uniform
vertex counts at every support budget.

For \(m>0\), \texttt{Review.minimum\_direct} in \texttt{formal/Minimum.lean}
equates \texttt{possible T 1 k} with placing natural multiplicities
directly on legal triples, using at most \(k\) of them, with uniform counts
within ranks and total \(m(m+1)\). The lemmas \texttt{direct\_lcm},
\texttt{consecutive\_lcm} and \texttt{minimum\_attained} establish divisibility
and attainment of the least total. The supplement includes separate
exports for this check and the reduction.

The interpretation as full chains, the LYM equivalence, minimality,
the complexity arguments and Theorem~\ref{thm:exact} rely on the written
proofs and cited results. Specialist assessment and priority remain open.

\subhead{Contributions and AI assistance}
Nicholas Beauchamp directed the research on representing complete histories
and requested formal verification. OpenAI Codex developed the construction,
proofs, formalization and checks, and wrote and revised the manuscript.
Anthropic Claude reviewed earlier drafts and reported a separate Nanoda
check of the reduction export.
\end{document}